\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,mathtools}
\usepackage[letterpaper,hmargin=1.05in,top=.83in,bottom=.85in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{14568C}
\usepackage[colorlinks=true,allcolors=linkblue]{hyperref}
\newcommand{\papertitle}{Any counterexample to Letac's dice conjecture\texorpdfstring{\\}{ }%
  has at least eight labels of submaximal probability}
\hypersetup{pdftitle={\papertitle},
 pdfauthor={twinheterodox},pdfsubject={Uniform sums of independent integer-valued random variables}}
\pdftrailerid{}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\one}{\mathbf{1}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\tool}[1]{\texttt{\detokenize{#1}}}
\title{\vspace{-2.25em}\papertitle}
\author{twinheterodox\\[-1pt]{\small Prepared with Codex}}
\date{\small December 7, 2026}
\begin{document}
\maketitle
\begin{abstract}
Letac conjectured that if the sum of two independent dice with finite
integer supports is uniform on its support, both dice must be fair.
We prove that any counterexample needs at least eight labels whose
probability is below the maximum on their own die, improving Yu's lower
bound of six \cite[Theorem~1]{yu-first}.
In particular, with five labels on one die and six on the other, uniform
sums are possible exactly when all thirty pairs give distinct totals, and
then only with fair dice. If one die in a counterexample has just one
below-maximum label, the other must have at least eight of its own.
The computer-assisted proof allows arbitrarily many labels of maximum
probability and arbitrary spacings between labels.
\end{abstract}

\section{Can loading fix a collision?}
Give one die five distinct integer labels and a second die six. Roll them
independently. If the thirty pairs give thirty different totals, fair dice
make every attainable total equally likely. Suppose instead that two pairs
give the same total. Could we restore uniformity by changing the label
probabilities? Take \(A=\{0,5,7,8,9\}\) and \(B=\{0,5,7,8,10,11\}\).
The four pairs of extreme labels give \(0,9,11,20\), each in just one way.
Two pairs of interior labels give the same total, \(5+7=7+5=12\).
We prove that no choice of positive probabilities makes all sixteen
attainable totals equally likely. The same conclusion holds for any five
and six labels as soon as two pairs give the same total.

Here a die is a random variable \(X\) with finite support in \(\Z\).
Its \emph{labels} are the integers of positive probability, and it is
\emph{fair} if those probabilities are all equal. Letac's conjecture says that
if the sum of two independent dice is uniform on its support, then both dice
must be fair. Krasner and Ranulac proved this in 1937 when the attainable sums
fill an interval \cite[pp.~397--399]{kr}. The general question, which allows
gaps among the totals, dates to Letac around 1969 according to
Ghidelli \cite[\S1]{ghidelli}.

Call a label of \(X\) \emph{lighter} if its probability is strictly less
than the greatest probability on \(X\), and let \(h_X\) count these labels.
The comparison is made separately on each die. Yu proved the conjecture
when \(h_X+h_Y\le5\) \cite[Theorem~1]{yu-first} and subsequently excluded
the split \(\{h_X,h_Y\}=\{1,5\}\) \cite[Theorem~1]{yu}.

\begin{theorem}\label{thm:seven}
Let \(X,Y\) be independent dice whose sum is uniform on its support.
If \(h_X+h_Y\le7\), both dice must be fair. Thus any counterexample to Letac's
conjecture requires at least eight lighter labels across the two dice.
\end{theorem}

\begin{theorem}\label{thm:one}
Under the same hypotheses on \(X,Y\) and their sum, if \(h_X=1\), then
\(h_Y\ge8\). The same holds with the dice interchanged.
\end{theorem}

Neither count limits the number of labels of maximum probability. Another
way to impose sparsity is to bound the size of one support. For example,
the trinomial theorem of Baravelli \cite[Theorem~1]{baravelli} proves fairness
when one die has just three labels, with no restriction on the other.
Theorem~\ref{thm:one} allows a die with one lighter label to have
arbitrarily many other labels.

\begin{corollary}\label{cor:support}
Fix nonempty finite integer sets \(A,B\) with \(|A|+|B|\le11\).
There are independent dice with these supports and uniform attainable sums
if and only if the map \((x,y)\mapsto x+y\) on \(A\times B\) is injective.
In that case the two uniform marginal distributions are the unique choice.
\end{corollary}
\begin{proof}
The least attainable total has precisely one representation. If a label
on the first die were more probable than its least label, pairing it with
the least label on the second would already exceed the probability of
the least total. Thus each least label has maximum probability on its own
die. Replacing both labels by their negatives proves the same for the greatest
labels. Two nonconstant dice therefore have at least four maximum-probability
labels between them, leaving at most seven lighter ones.
Theorem~\ref{thm:seven} forces both dice to be fair. A constant die simply
translates the other, so that case gives the same conclusion.

With both dice fair, each pair has probability \(1/(|A||B|)\).
A repeated total is then more likely than the least total.
Conversely, injectivity gives every attainable total exactly one pair and
hence the same probability. Taking \(|A|=5,\ |B|=6\) proves the assertion
in the opening paragraph.
\end{proof}

The point of counting lighter labels is that a single weight is felt at
many totals. If a particular label must help supply the missing probability
at one total, its pairings at the other totals are already prescribed.
Section~\ref{sec:weights} exhibits twelve local equations that admit exact
weights and shows by hand why those weights cannot extend to dice.
Section~\ref{sec:positions} turns the same observation into a finite proof
for arbitrary spacings. Section~\ref{sec:one} treats a single lighter label
and completes the proofs of both theorems.

\section{Weights at neighboring totals}\label{sec:weights}
\subsection{What is left to fill a total}
Translate the smallest label on each die to zero. Divide the probabilities
on each die by its probability at zero, and denote the resulting sequences
by \(A_i,B_j\), extending both by zero outside their supports. The least
total has one representation. Independence and uniformity say exactly that
\begin{equation}\label{eq:conv}
 C_k=\sum_{i+j=k} A_iB_j\ \in\{0,1\},\qquad A_0=B_0=1 .
\end{equation}
Every entry lies in \([0,1]\) by pairing it with the opposite entry at zero.
Both last entries are~1 since their product is~1. We call an entry equal
to~1 a \emph{unit} and an entry strictly between 0 and 1 \emph{fractional}.
Fractional entries correspond exactly to lighter labels. In polynomial
terms, \(A(x)B(x)=\sum C_k x^k\) is monic with coefficients 0 or 1.
This is the usual equivalent formulation of the conjecture
\cite[\S1]{ghidelli}.

We recall Yu's endpoint observations \cite[\S4, eq.~(1)]{yu}.
At the first index \(t\) with a fractional entry in either sequence,
the contributions to \(C_t\) other than \(A_t+B_t\) are integers.
Consequently both entries at \(t\) are fractional and \(A_t+B_t=1\).
In particular either both dice are fair or both have lighter labels.
Reverse both sequences. The last fractional entries are complementary as
well and lie at equal distances from the last indices of their own sequences.

It helps to write the first fractional position as zero on each die.
In these new coordinates let \(F,G\) be the fractional positions, with
weights \(a_f,b_g\), and \(U,V\) the respective unit positions. Write
\(p=\max F,\ q=\max G\). If \(m,n\) were the two largest original indices,
then \(p-q=m-n\). In a loaded pair \(m\ne n\), since at a common positive
index \(m=n\) the two distinct endpoint pairs would both contribute 1.
Thus \(p\ne q\). In these coordinates the endpoint exclusions read
\begin{equation}\label{eq:forbid}
 U\cap\bigl(F\cup G\cup(p-q+G)\bigr)=\varnothing,\qquad
 V\cap\bigl(G\cup F\cup(q-p+F)\bigr)=\varnothing .
\end{equation}
Indeed, a unit and a fractional entry on the same die cannot occupy
the same position. A unit of the first die at \(g\in G\) would fill the
original total \(t+g\) with the zero-index unit of the second, while the
opposite pair already contributes \(B_{t+g}>0\). At the upper end, a
first-die unit at centered position \(p-q+g\), paired with \(B_n\), would
fill the same original total \(t+(p-q+g)+n=t+g+m\) where \(A_mB_{t+g}>0\).
Exchanging the dice gives the other formula.

At a centered total \(z\), corresponding to the original total \(2t+z\),
the contributions with at least one fractional partner add to
\begin{equation}\label{eq:row}
 T(z)=
 \sum_{\substack{f\in F,\,g\in G\\f+g=z}}a_fb_g
 +\sum_{g\in G}\one_U(z-g)b_g+\sum_{f\in F}\one_V(z-f)a_f .
\end{equation}
If \(T(z)>0\), a pair of units cannot occur at \(z\), since that pair
alone contributes 1. It follows that \(T(z)\in\{0,1\}\) at every total.
In particular \(T(z)=1\) on \(F+G=\{f+g:f\in F,\,g\in G\}\).

\subsection{A case one can follow by hand}
Suppose that all fractional weights on a given die are the same. The
following result reaches beyond Theorem~\ref{thm:seven} in the case of
four lighter labels on each die.
\begin{proposition}\label{prop:constant}
If two loaded dice with uniform attainable sums each have a common
probability for all their lighter labels, one of the dice has at least
five lighter labels. In particular the split \(4+4\) is impossible
under this hypothesis.
\end{proposition}

To see why totals outside \(F+G\) matter, first take
\[
 F=\{0,1,10\},\qquad G=\{0,100,1000,10000\},\qquad
 a=(\sqrt5-1)/2,\quad b=1-a.
\]
Give every entry in \(F\) weight \(a\) and every entry in \(G\) weight \(b\).
Each of the twelve totals \(f+g\) has just one fractional pair. All twelve
equations there can be filled in the same way, since \(ab+2b=1\).
At \(f+g\) choose two distinct \(g'\in G\setminus\{g\}\) and put units at
\(f+g-g'\) on the first die. When \(f=0\) omit \(g'=0\), and when \(f=10\)
omit \(g'=10000\). This leaves at least two choices in every row.
For instance, at \(1+1000=1001\), units at 1001 and 901 pair with
0 and 100 on the second die. These give the two terms of weight \(b\).
The nonzero ordered differences in \(G-G\) are distinct. This fact and
the three distinct residues of \(F\) modulo 100 show that the chosen
positions satisfy \eqref{eq:forbid} and occur in just one of the twelve
rows each. No unit of the second die is needed there.

Now consider the rows at \(100\) and \(1000\). Both have \(f=0\), so
\(g'=0\) and \(g'=g\) are excluded. Each row must use \(g'=10000\),
placing units at \(100-10000=-9900\) and \(1000-10000=-9000\) on the
first die. Pair them with \(1000\) and \(100\), respectively, on the
second die. Both pairs give the same total,
\[
                   -9900+1000=-9000+100=-8900 .
\]
The two pairs contribute \(b\) each. Since \(-8900\notin F+G\), every
further positive contribution has weight \(a\), \(b\), or \(1\), each
at least \(b\). With \(2b<1<3b\), the remaining gap cannot be filled.

\begin{proof}[Proof of Proposition~\ref{prop:constant}]
Let \(a,b\) be the common fractional weights, so \(a+b=1\).
At the least total of \(F+G\), a single fractional pair contributes \(ab\).
Both kinds of mixed pair together would already contribute \(a+b\).
One mixed pair alone is insufficient, since \(ab+a=1-b^2\) and
\(ab+b=1-a^2\). Exchange the dice if necessary so that
\[
                           ab+\ell b=1,\qquad \ell\ge2 .
\]
Then \(b^2-(\ell+1)b+1=0\). Its root \(0<b<1\) is irrational by the
rational root theorem. At any total with \(T(z)>0\), let \(k,i,j\) count
the contributions of weights \(ab,a,b\), respectively. Substitution gives
\[
                  1=kab+ia+jb=k+i+(j-i-k\ell)b .
\]
Thus \(k+i=1\) and \(j=i+k\ell\). Every total in \(F+G\) has exactly one
fractional pair and exactly \(\ell\) mixed pairs of weight \(b\).
Conversely, two mixed pairs of weight \(b\) force their total into \(F+G\).

The least total already used \(\ell\) distinct labels of \(G\) besides 0,
so \(q>0\). At \(q\in F+G\), neither \(0\) nor \(q\) in \(G\) can partner a unit
in \(U\), since the required partners \(q\) and 0 belong to \(G\).
Hence \(\ell\le |G|-2\). Suppose equality holds. Every interior
\(g\in G\) then requires \(q-g\in U\). For distinct interior \(g<h\)
this implies \(g+h\ne q\), since \(U\cap G=\varnothing\).
Such \(g,h\) exist because \(\ell\ge2\).

At total \(g\), the positions 0 and \(g\) in \(G\) have forbidden
partners. All other positions must participate, including \(q\). Thus
\(g-q\in U\), and likewise \(h-q\in U\). At total \(p+g\), the partners
of \(g\) and \(q\) would be \(p\) and \(p-q+g\), both forbidden by
\eqref{eq:forbid}. The remaining positions include 0, forcing
\(p+g\in U\). Similarly \(p+h\in U\).

Pair \(g-q\) with \(h\) and \(h-q\) with \(g\). The two weight-\(b\)
contributions force \(g+h-q\in F+G\), hence \(g+h\ge q\).
Pair \(p+g\) with \(h\) and \(p+h\) with \(g\). Now
\(p+g+h\in F+G\), hence \(g+h\le q\). This contradicts \(g+h\ne q\).
It follows that \(|G|\ge\ell+3\ge5\).
\end{proof}

\section{Covering every placement of the lighter labels}\label{sec:positions}

Suppose a unit at \(z-g\) on the first die helps fill the total \(z\in F+G\).
The same unit pairs with every \(g'\in G\), contributing \(b_{g'}\) at
\(z+g'-g\). A unit on the second die gives the analogous shifts by \(F-F\).
This leads to the finite set of totals
\begin{equation}\label{eq:positions}
             \mathcal R=(F+G)+\bigl((F-F)\cup(G-G)\bigr).
\end{equation}
For example, the two endpoints of \(F\) in the split \(2+5\) give only
one positive difference, whatever their distance. The difficulty is that a
shifted total might coincide with a different total in \(F+G\), acquiring
an extra product in \eqref{eq:row}. We describe two ways to account for
every such coincidence.

\subsection{The tests on weights and positions}

Let \(r=|F|\) and \(s=|G|\). There are \(r+s-2\) position parameters,
since both sets start at zero. They are strictly ordered within each die
and \(p\ne q\). For example \(F=\{0,p\}\) and \(G=\{0,v,w,q\}\) in the
split \(2+4\), where \(p>0\) and \(0<v<w<q\). Every total in
\(\mathcal R\) and every possible unit partner there is a linear form in
these parameters. We allow real values for the parameters throughout,
so every choice of integer positions is included. Reversing both dice
preserves the spans and permits \(a_0\le a_p\). In the split \(3+3\)
we may also exchange the dice to arrange \(p<q\).

At each total being tested, give each possible unit partner on its own
die a Boolean indicator. Reuse the indicator whenever the position is the
same, and give it value zero at every forbidden position in
\eqref{eq:forbid}. Units capable of contributing at a total in \(F+G\)
lie in \(U_0=(F+G)-G\) or \(V_0=(F+G)-F\), on their respective dice.
Other unit positions can still contribute at the shifted totals.
No bound on the number of unit labels is imposed.

With the indicators fixed, the only nonlinear quantities left in
\eqref{eq:row} are the products. Use a variable \(h_{fg}\) for \(a_f b_g\).
Every actual product satisfies the linear inequalities
\begin{equation}\label{eq:relax}
       \max(0,a_f+b_g-1)<h_{fg}<\min(a_f,b_g).
\end{equation}
The lower bounds follow from positivity of \(a_fb_g\) and of
\((1-a_f)(1-b_g)\). Within one row or column of the product matrix,
multiplication preserves the order of the other weights, including ties.
The endpoint relations give
\[
 h_{00},h_{pq}\le\tfrac14,\qquad h_{0q}-h_{p0}=a_0-a_p .
\]
For the larger positional proof of \(2+5\) we also use the size of a
difference. If \(b_{g'}>b_g\), then
\(0<h_{fg'}-h_{fg}<b_{g'}-b_g\), and likewise on exchanging the factors.
All these conditions are necessary. Inconsistency already under these
conditions rules out the true product weights.

There is one more way in which an assignment at one total constrains
another. In the seven-label calculations, suppose the indicators select
both \(u\in U_0\) and \(v\in V_0\). The unit pair fills \(u+v\) entirely.
Thus \(u+v\) cannot equal \(f+g\) for any \(f,g\). It also cannot equal
\(u'+g\) or \(f+v'\) if the indicated unit \(u'\) or \(v'\) is selected.
These exclusions require only equality of positions and positivity of the
weights.

\subsection{Why exceptional spacings cannot escape a finite check}

Start with the whole real parameter space. At later steps work in a
subspace \(L\) specified by homogeneous rational linear equations on the
positions. Identify positions on a given die, and totals, whenever their
linear forms agree identically on \(L\). On a selected list of totals
\(z\) impose \eqref{eq:row} with each product replaced by \(h_{fg}\),
requiring \(T(z)=0\) or \(1\). Include in its product sum precisely
the pairs for which \(z=f+g\) holds identically on \(L\).

For the split \(2+4\) above, the row at \(z=p\) contains \(h_{p0}\)
from the pair \((p,0)\). On the subspace \(p=v\), the pair \((0,v)\)
adds \(h_{0v}\) to the same row. If two candidate positions for a unit
coincide, both indicators take the same value, 1 if a unit occupies that
position and 0 otherwise. Each mixed term already has an indicator in its row.

\begin{lemma}\label{lem:cover}
If this system has no solution, every actual pair of dice in \(L\)
must satisfy at least one additional equality \(z=f+g\), for a selected
total \(z\), which is not an identity on \(L\).
\end{lemma}
\begin{proof}
Suppose there is no such additional equality at the actual positions.
Assign each formal unit indicator its actual truth value and each
\(h_{fg}\) its actual product. When two different formal unit positions
coincide after substitution, they receive the same truth value. A new
coincidence with a forbidden position simply gives value zero.
Each mixed sum in \eqref{eq:row} runs once over the distinct fractional
labels of one die, so these assignments count each actual pair once.
By hypothesis the fractional pairs in each selected total are exactly
the ones already included. Even if two selected totals coincide, the
equations for both therefore hold. The exclusions involving two units
use identities on \(L\) and continue to hold at the chosen positions.
This supplies a solution to the system, a contradiction.
\end{proof}

For each additional equality, restrict to \(L\cap\{z=f+g\}\) if it meets
the permitted order and unequal-span conditions. It has smaller dimension.
A certificate records the resulting subspaces and, for each, a sufficient
list of totals. Coverage can be verified directly. From each listed
subspace remove the exceptional hyperplanes \(z=f+g\) for its selected
totals. The geometric check asks whether an admissible placement lies
outside the union of all the remaining sets. In each of the four cases
below that system has no solution. Thus even dice with arbitrarily
distant labels lie in a region covered by a weight contradiction.

\begin{proposition}\label{prop:positions}
The four splits \(2+4,\ 3+3,\ 2+5,\ 3+4\) are impossible.
\end{proposition}
\begin{proof}[Computer-assisted proof]
Applying Lemma~\ref{lem:cover} gives the following finite lists.
The third column counts distinct linear forms in \(\mathcal R\) before
any specialization. The last column gives the maximum number of total
equations needed at any one subspace.
\begin{center}
\begin{tabular}{@{}ccrrr@{}}
\toprule
Split & Parameters & Formal totals & Subspaces & Max.\ totals used\\
\midrule
\(2+4\)&4&64&109&12\\
\(3+3\)&4&63&62&11\\
\(2+5\)&5&120&1,306&21\\
\(3+4\)&5&120&368&12\\
\bottomrule
\end{tabular}
\end{center}
The accompanying files give the equations defining each subspace and its
selected totals. The checks described in Section~\ref{sec:verification}
verify coverage and a contradiction in the weights at each entry.
Lemma~\ref{lem:cover} then excludes all four splits. We next describe
a second, shorter certificate for \(2+5\).
\end{proof}

\subsection{The single distance in the split \texorpdfstring{\(2+5\)}{2+5}}

Write \(F=\{0,p\}\) and \(G=\{0,g_1,g_2,g_3,q\}\).
The ten fractional pairs give totals in \(G\cup(p+G)\). Two give the
same total exactly when two elements of \(G\) differ by \(p\).
Draw a directed edge from \(g\) to \(g+p\) whenever both occur.
Each connected component is a chain, and once its indices are known
its positions are fixed up to translation. The possible components
therefore form set partitions of five ordered indices. Of the 52
partitions, 41 permit the strict order, \(p\ne q\), and the absence
of any unlisted edge. Grouped by zero through four edges, their counts
are \(1,9,20,10,1\).

The four-edge case can be excluded immediately. Here
\(G=\{0,p,2p,3p,4p\}\). At total \(p\) the possible unit partners on
the first die are \(p,0,-p,-2p,-3p\), all forbidden by \eqref{eq:forbid}.
On the second die they are \(0,p\), both fractional. Write
\(a=a_0,\ c=a_p\). The only two contributions sum to
\[
                       a b_p+c(1-a)< a+(1-a)=1,
\]
too little for an attainable total.

In every chain pattern, the fractional pairs at each base total
\(z\in F+G\) are known exactly. Impose \(T(z)=1\) there. A unit chosen
at such a total also contributes at its shifted totals, and at each of
these its contributions together with those of the other chosen units
cannot exceed 1. For a shifted total \(w\) formally distinct from every
base total, list its seven possible mixed-pair indicators. Either \(w\)
lies outside \(F+G\), in which case its mixed contributions sum to zero
or one, or it coincides with a base total \(z\), in which case all seven
indicators agree with those at \(z\). Allow the latter choice for every
equality \(w=z\) compatible with the chain origins. Testing each such
equality separately enlarges the set of possibilities and preserves
every true pair of dice.

For the pattern without edges one further set of inequalities is
helpful. With \(a\le c\), multiplication by \(a,\ c-a,\ 1-c\) preserves
all comparisons among the five opposite weights, including comparisons
with zero and one, whenever the multiplier is positive. At \(b_g\)
these three products are \(h_{0g},\ h_{pg}-h_{0g},\ b_g-h_{pg}\).
They give linear tests on the same variables. The certificate verifies
the partition and coincidence tests and proves the resulting weight
system inconsistent in each of the 41 patterns. Section~\ref{sec:verification}
gives the replay for this smaller proof.

\section{When one die has a single lighter label}\label{sec:one}

With only one fractional weight on the first die, we can work mostly
with the weights themselves. Return to the original coordinates of
\eqref{eq:conv}, in which the least position on each die is zero.
Write \(a=A_t\) for the sole fractional coefficient of the first
die. Both endpoint fractional weights of the other die equal \(b=1-a\).
Its lower fractional endpoint is at \(t\). Denote its interior fractional
positions by \(f_1,\ldots,f_k\), with weights \(d_i=B_{f_i}\).
The splits \(1+6\) and \(1+7\) correspond to \(k=4\) and \(k=5\).

All these fractional weights are irrational algebraic integers.
Indeed the two generating polynomials are monic factors of the monic
integer polynomial \(AB\). Their coefficients are signed elementary
symmetric functions of roots of \(AB\), hence algebraic integers.
A rational algebraic integer cannot lie strictly between 0 and 1.
This observation is used in earlier work on the factorization problem
\cite{hare,yu}.

\subsection{Which weights can fill a total?}

At total \(t+f_i\), the product \(ad_i\) accounts for part of the unit
mass. The rest must come from fractional entries on the second die
paired with units on the first. Its lower fractional endpoint cannot
help, since the partner would be \(A_{f_i}\), forbidden by \(B_{f_i}>0\)
and the two constant terms. The upper fractional endpoint lies at
\(w=t+n-m\), where \(m,n\) are the two largest original indices.
Its partner would be \(f_i+m-n\), excluded by the reversed argument
in \eqref{eq:forbid}. The label \(f_i\) itself is already paired with \(a\).
At \(2t\) the analogous endpoint product is \(a(1-a)\). Consequently
there are nonempty subsets \(M_i\subseteq\{1,\ldots,k\}\setminus\{i\}\)
and \(K\subseteq\{1,\ldots,k\}\) satisfying
\begin{equation}\label{eq:subsets}
      a d_i+\sum_{j\in M_i}d_j=1,\qquad
      \sum_{j\in K}d_j=1-a+a^2 .
\end{equation}
These are Yu's endpoint and interior equations \cite[eq.~(4)]{yu}.
Yu also showed that some subset of the fractional labels of the second
die has weights summing to 1 \cite[pp.~3--4]{yu}. Counting the two endpoints
as distinct labels, we obtain
\begin{equation}\label{eq:one-subset}
        \sum_{j\in J}d_j+\lambda(1-a)=1
        \quad\text{for some }J\subseteq\{1,\ldots,k\},
                    \quad\lambda\in\{0,1,2\}.
\end{equation}
With four interior weights, \eqref{eq:subsets} and \eqref{eq:one-subset}
already rule out every candidate. With five, some candidates survive.
If the same interior label contributes at both \(2t\) and \(t+f_i\),
we can specify two labels that must occur together in a subset of weight~1.

\begin{lemma}\label{lem:shared}
If \(K\cap M_i\ne\varnothing\), there is a subset of fractional labels
on the second die whose weights sum to~1 and which contains both the
lower fractional endpoint and the label \(f_i\).
\end{lemma}
\begin{proof}
Choose \(j\in K\cap M_i\). The partners of \(f_j\) used at \(t+f_i\)
and \(2t\) are units at \(u=t+f_i-f_j\) and \(v=2t-f_j\), respectively.
Since \(u+t=v+f_i\), this new total receives \(A_uB_t=b\) and
\(A_vB_{f_i}=d_i\) from distinct labels. If \(u=0\), the additional
term \(A_tB_0=a\) would give \(a+b+d_i>1\). Thus \(u>0\).
At total \(u\), \(A_uB_0=1\) forces \(B_u=0\) from the distinct
term \(A_0B_u\). Hence \(A_tB_u=0\) at total \(t+u\), excluding
the only possible contributor using the fractional entry of the first
die. A unit pair would exceed the available mass. All positive
contributions are therefore fractional entries of the second die
paired with units of the first. They sum to 1 and include \(b,d_i\).
\end{proof}

For an example that survives \eqref{eq:subsets} and \eqref{eq:one-subset},
take \(a=(\sqrt5-1)/2,\ b=1-a\) again. Try two interior weights \(a\)
and three interior weights \(b\). An \(a\)-row uses the other \(a\),
since \(a^2+a=1\). A \(b\)-row uses the other two interior weights
\(b\), since \(ab+2b=1\). The lower endpoint needs \(2b\). It must
choose two of the three interior \(b\)'s, as \(b\) is irrational and
\(a=1-b\). Certainly \(a+b=1\). Yet any such choice of two labels
shares a label with a \(b\)-row. Lemma~\ref{lem:shared} now requires
a sum-one subset containing two \(b\)'s. Together they weigh less
than 1, and adding even the smallest available weight gives \(3b>1\).

\subsection{The finite calculation in the single-label case}

\begin{proposition}\label{prop:one}
The splits \(1+6\) and \(1+7\) are impossible.
\end{proposition}
\begin{proof}[Computer-assisted proof]
Let \(M\) be the zero-diagonal matrix of zeros and ones recording row
sets \(M_i\). The first equations of \eqref{eq:subsets} are
\((aI+M)d=\mathbf1\), where \(\mathbf1\) is the column of ones.
Put \(D(x)=\det(xI+M)\). Let \(N_i(x)\) be that determinant with its
\(i\)th column replaced by \(\mathbf1\). If \(D(a)\ne0\), Cramer's
rule gives \(d_i=N_i(a)/D(a)\). The endpoint condition in
\eqref{eq:subsets} makes \(a\) a zero of the monic polynomial
\begin{equation}\label{eq:poly}
            (1-x+x^2)D(x)-\sum_{j\in K}N_j(x).
\end{equation}
For each choice of \(M,K\), factor \eqref{eq:poly} over \(\Q\).
Retain its irreducible factors \(g\) of degree at least two having
a real root in \((0,1)\), tested by Sturm's theorem. All the subset
equalities can now be tested exactly in \(\Q[x]/(g)\). If instead
\(D(a)=0\), consistency requires every \(N_i(a)=0\). In that case
take the candidate factors \(g\) from the common greatest common divisor
of \(D,N_1,\ldots,N_k\).

For \(k=4\) each row has seven possibilities, giving \(7^4=2{,}401\)
labelled matrices. In the nonsingular case 4,966 pairs \((M,g)\) meet
the endpoint condition. Of these, 348 meet \eqref{eq:one-subset}.
In every one \(N_i=D\bmod g\) for some \(i\), which would give \(d_i=1\).
In the singular case the common greatest common divisor has no root in
\((0,1)\) for any of the matrices. This excludes \(1+6\).

For \(k=5\) there are \(15^5=759{,}375\) labelled matrices, or 6,874
up to simultaneous permutation of the five indices. In the nonsingular
case, discarding rational interior weights and testing
\eqref{eq:one-subset} leaves 115 matrix and factor pairs. In the
singular case four matrix and factor pairs survive the common-divisor
test. For each, adjoin both subset equations for every possible choice
of \(K,J,\lambda\). Row reduction gives an inconsistency or full column
rank in every case. Thus no solutions with weights in a larger field
are missed. After the same irrationality test and the removal of duplicate
assignments for a given matrix, the four counts are \(2,3,5,9\), for
a total of 19 assignments.

For each of the \(115+19\) assignments, list every possible lower
endpoint set \(K\). There are 185 choices across the list. In every
case some \(i\) with \(K\cap M_i\ne\varnothing\) admits no sum-one
subset containing both prescribed labels. Lemma~\ref{lem:shared} excludes
all 185. The two exact enumerations are supplied with the paper as
described in Section~\ref{sec:verification}. This proves the \(1+7\)
exclusion.
\end{proof}

\begin{proof}[Proof of Theorems \ref{thm:seven} and \ref{thm:one}]
If exactly one die has lighter labels, the first fractional index on
that die contradicts endpoint complementarity. When both have lighter
labels, Yu covers a total of at most five and the split \(1+5\).
For a total of six the other possibilities are \(2+4,3+3\), both
excluded by Proposition~\ref{prop:positions}. For a total of seven the
possibilities are \(1+6,2+5,3+4\), excluded by
Propositions~\ref{prop:one} and~\ref{prop:positions}. This proves
Theorem~\ref{thm:seven}. If one die has precisely one lighter label,
the only further case needed for Theorem~\ref{thm:one} is \(1+7\),
also excluded by Proposition~\ref{prop:one}.
\end{proof}

The first unexcluded splits at eight lighter labels are \(2+6,\ 3+5\)
and \(4+4\), with the repeated-weight restriction of
Proposition~\ref{prop:constant} in the last case. If a counterexample
has exactly twelve support labels altogether, its four extreme labels
must be its only maxima. Its support sizes would therefore have to be
\((4,8),\ (5,7)\), or \((6,6)\), up to exchange. Whether a
counterexample exists remains open.

\section{Verification}\label{sec:verification}

The positional proofs have two finite parts. One verifies that the
listed cases cover all spacings. The other proves that the weight
constraints in each case are inconsistent. The companion archive
\href{https://github.com/twinheterodox/combinatorics-and-probability/releases/download/letac-v1.0.0/letac-proofs-v1.zip}{\nolinkurl{letac-proofs-v1.zip}}
contains the position lists,
the programs that reconstruct the rational linear constraints, and the
proofs for the standalone checker. The compact verification uses 110 proofs for
\(2+4\), 63 for \(3+3\), 83 for the chain proof of \(2+5\), and 369
for \(3+4\). Of these 625 proofs, 45 concern geometry and 580 concern
weights. The separate \(1+6\) and \(1+7\) programs use exact polynomial
factorization, Sturm counts and arithmetic in number fields to check
the enumerations of Proposition~\ref{prop:one}.

Extract the archive, install the dependencies listed in
\tool{checks/README.md}, and run the following command from the directory
containing \tool{checks/}.
\begin{center}
{\small\verb|python3 checks/verify.py --jar /path/to/smtinterpol.jar|}
\end{center}
This command verifies the 625 proofs and runs both algebraic enumerations.
The same guide gives the separate command for the 1,306-subspace proof of
\(2+5\). The shorter proof suffices for Theorem~\ref{thm:seven}.
Two collaborating Codex reviewers checked the mathematical arguments
and exposition of the December 7, 2026 manuscript and independently
replayed the compact verification. The derivations in
Sections~\ref{sec:weights}--\ref{sec:one} explain why the finite
checks apply to dice. Appendix~\ref{app:field-bounds}
gives further restrictions on the fields generated by the weights
when one die has exactly two lighter labels.

\appendix
\section{Coefficient fields when one die has two lighter labels}
\label{app:field-bounds}

Suppose the first die has two fractional coefficients \(a,c\).
If \(c\) has degree four over \(\Q(a)\), for example, the other die
needs at least eight fractional coefficients, wherever its labels are
placed. The reason is that replacing \(c\) by a conjugate
keeps the product polynomial fixed. The other factor must accommodate
the extra conjugate factors, and their coefficients can be detected at
both ends of that factor. In the first open split \(2+6\),
Proposition~\ref{prop:relative-field} shows that \(c\) has degree at most
three over \(\Q(a)\) and that \(a\) has degree at most three over \(\Q(c)\).

Use the normalization of \eqref{eq:conv}. Thus \(A,B\) are polynomials
with nonnegative real coefficients, both have constant and leading
coefficient \(1\), and \(P=AB\) has coefficients in \(\{0,1\}\).
Write \(A_t=a,\ A_u=c\) for the two fractional coefficients of \(A\),
where \(0<t<u<m=\deg A\). Put \(n=\deg B\), \(s=m-u\), and let \(h\)
count the fractional coefficients of \(B\). By Yu's endpoint argument
\cite[\S4]{yu}, the first and last fractional coefficients of \(B\) are
\(B_t=1-a\) and \(B_{n-s}=1-c\).

We use two elementary arithmetic facts. First, the coefficients of each
factor are algebraic integers. Indeed, its roots are roots of the monic
integer polynomial \(P\), and its coefficients are signed elementary
symmetric functions of those roots. A fractional coefficient is therefore
irrational, since the only rational algebraic integers are integers.
This is the integrality observation used in the normalized setting
by Yu \cite[\S4]{yu}. Second, the field of all coefficients of both
factors is \(K=\Q(a,c)\). All coefficients of \(A\) lie in \(K\),
and formal division of \(P\) by \(A\) at zero puts every coefficient
of \(B\) in \(K\).

\subsection{Degrees forced by the coefficients of the other die}

\begin{proposition}\label{prop:relative-field}
If \(D=[K:\Q(a)]>1\), then \(h\ge 2D\). The same bound holds with
\(D=[K:\Q(c)]>1\).
\end{proposition}

\begin{proof}
Fix \(E=\Q(a)\). The degree \(D\) is the degree of the minimal
polynomial of \(c\) over \(E\). Write \(A=W+cx^u\) with \(W\in E[x]\).
Let \(c=c_1,c_2,\ldots,c_D\) be the conjugates of \(c\) over \(E\).
Each \(A^{(i)}=W+c_i x^u\) divides \(P\), since \(P\) is rational and we
can apply the embedding \(c\mapsto c_i\) to \(AB=P\).
This divisibility holds even for a nonreal conjugate.
Two different conjugates are coprime. Their difference is a nonzero
multiple of \(x^u\), and both have constant term \(1\). Consequently
\[
               B=H\prod_{i=2}^{D} A^{(i)},\qquad H\in E[x].
\]
Indeed \(\prod_{i=1}^{D}A^{(i)}\) lies in \(E[x]\) by symmetry in the
conjugates, and \(H\) is the quotient of \(P\) by this product.
The polynomial \(H\) is monic and \(H(0)=1\).
It must have an irrational coefficient. Each \(A^{(i)}\) has coefficient
\(a\) at \(t\) and integer coefficients below \(t\), so if \(H\)
were rational then \(B_t\) would be \((D-1)a\) plus a rational number.
But \(B_t=1-a\) and \(a\) is irrational. Thus \(H\) has at least three
nonzero coefficients, and \(n=(D-1)m+\deg H>(D-1)m\).

To see where a new fractional coefficient must occur, divide at zero.
Below degree \(u\), division by \(A\) agrees with division by \(W\).
At degree \(u\) the term \(cx^u\) gives \(B_u=e-c\) for some \(e\in E\).
Since \(c\notin E\), this coefficient must be fractional.
More generally, in the \(E\)-basis \(1,c,\ldots,c^{D-1}\), the
highest power in \(B_{ju}\) is exactly \(c^j\) for \(1\le j<D\). Indeed,
\[
                 B=\sum_{\ell\ge0}
                  (-c)^\ell x^{\ell u}\frac{P}{W^{\ell+1}} .
\]
At \(ju\) the term \(\ell=j\) contributes \((-c)^j\), since \(P(0)=W(0)=1\).
Every earlier term has lower degree in \(c\), and every later term has
higher degree in \(x\). Reversing both factors, as in
Hare's reciprocal symmetry \cite[Theorem~1.1]{hare}, places \(c\) at
\(s=m-u\) and gives the same highest power at \(k=n-js\).
The two lists are disjoint because \((D-1)u<n-(D-1)s\).
In particular, the powers \(1\le j\le D-2\) account for \(2(D-2)\)
distinct coefficients outside \(E\).

There is an extra coefficient at the highest power. In the whole
polynomial \(B\), the coefficient of the basis vector \(c^{D-1}\) is
\[
                        (-1)^{D-1}x^{(D-1)u}H .
\]
In fact, the elementary symmetric function of order \(k\) in
\(c_2,\ldots,c_D\) is a polynomial of degree \(k\) in \(c\) with leading
coefficient \((-1)^k\). Compare coefficients of \(z^k\) in
\(\prod_{i=1}^{D}(1+c_i z)/(1+cz)\), whose numerator lies in \(E[z]\).
In \(\prod_{i=2}^{D}(W+c_i x^u)\) only the term taking all \(D-1\)
conjugates can therefore contribute to \(c^{D-1}\).
The three or more nonzero coefficients of \(H\) give as many distinct
coefficients of \(B\) with highest power \(c^{D-1}\). All coefficients
counted so far are outside \(E\), hence fractional. Finally \(B_t=1-a\)
is fractional and lies in \(E\). The count is at least
\(2(D-2)+3+1=2D\). Reversing \(A,B\) exchanges the two endpoint
weights and proves the assertion over \(\Q(c)\).
\end{proof}

For a rational affine relation between the two weights one can bound
their absolute degree, even though either weight generates \(K\).

\begin{proposition}\label{prop:affine-field}
Suppose \(c=v+ra\) with \(v,r\in\Q\). If \(d=[\Q(a):\Q]\), then
\(h\ge 2d-3\).
\end{proposition}

\begin{proof}
Since \(c\) is irrational, \(r\ne0\). Write
\[
       A=W_0+aL,\qquad L=x^t+rx^u,\qquad W_0\in\Q[x].
\]
In \(B=\sum_{\ell\ge0}(-a)^\ell L^\ell P/W_0^{\ell+1}\), the least
term of \(L^\ell\) is \(x^{\ell t}\). Hence for \(1\le j<d\), the
highest power of \(a\) in \(B_{jt}\), in the basis through \(a^{d-1}\),
is exactly \(a^j\). In the reversed factor \(c\) occurs first, and
\(a=(c-v)/r\) is affine in \(c\). The same argument gives degree \(j\)
in \(c\) at \(B_{n-js}\). Substituting \(c=v+ra\) preserves that degree.
A position on both lists must therefore have the same \(j\) on each.
It then satisfies \(j(t+s)=n\), which permits at most one common position.
This gives \(2(d-1)-1\) distinct fractional coefficients.
\end{proof}

\subsection{Field restrictions for four fractional coefficients}
\label{sec:four-field}

Theorem~\ref{thm:seven} excludes \(h=4\) altogether. The next two
deductions show how far the arithmetic of the coefficients alone takes
us in this split.

\begin{proposition}\label{prop:four-field}
If \(h=4\), then \(\Q(a)=\Q(c)=K\).
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:relative-field}, the only possible nontrivial
degree over \(E=\Q(a)\) is two. Suppose it occurs. With \(c'\) the
other conjugate, put \(A'=W+c'x^u\). As in that proof, \(B=HA'\).
Since \(c'=\operatorname{Tr}_{K/E}(c)-c\), the coefficient of the
basis vector \(c\) in \(B\) is \(-x^u H\). Only three fractional
coefficients of \(B\) are available besides \(B_t\in E\).
Thus \(H\) has precisely three terms, its constant and leading terms
and one irrational coefficient. The latter must occur at \(t\).
At an earlier index \(i<t\) it would give \(B_i=A'_i+H_i\)
irrational since \(A'_i\in\{0,1\}\). A later index would give \(B_t=A'_t=a\),
contradicting \(B_t=1-a\). Comparing at \(t\) now gives
\[
         H=1+(1-2a)x^t+x^k,\qquad k>t.
\]
The four fractional positions in \(B\) are \(t,u,u+t,u+k\).

We claim \(u=k=2t\). If \(u\ne2t\), then \(B_{2t}\), \(A'_{2t}\)
and \(A'_{2t-k}\) are integers, including zero for an out-of-range
index. In \(B_{2t}=A'_{2t}+(1-2a)a+A'_{2t-k}\) this would make
\(a(1-2a)\) an integer. Its value is greater than \(-1\) and at most
\(1/8\), and zero would require \(a=1/2\). Thus \(u=2t\).
If \(k\ne2t\), both \(B_{k+t}\) and \(A'_{k+t}\) are integers and
\(A'_k\in\{0,1\}\). But
\[
              B_{k+t}-A'_{k+t}=A'_k+(1-2A'_k)a
\]
is irrational. This proves the claim.

Now let \(A_i=1\) with \(i\notin\{0,3t\}\). Such \(i\) also differs
from \(t,2t\). The equality
\(B_{i+t}=A'_{i+t}+(1-2a)+A'_{i-t}\) is impossible, since the left
side and both coefficients of \(A'\) displayed on the right are integers.
Thus the only unit positions are \(0,3t\), the latter being forced by
\(m>2t\) and \(A_m=1\). In \(y=x^t\), the support of \(A\) is
\(\{0,1,2,3\}\). Since \(B=HA'\) has degree \(5t\), its four
fractional entries and two endpoints give support \(\{0,1,2,3,4,5\}\)
in \(y\). Positivity and \eqref{eq:conv} force
\(P=1+y+\cdots+y^8\). This polynomial has no real root, whereas its
real cubic factor \(A\) does. Hence \(K=E\). Reversal gives
\(K=\Q(c)\) as well.
\end{proof}

\begin{proposition}\label{prop:four-affine}
Suppose \(h=4\) and \(c=v+ra\) with \(v,r\in\Q\).
Then \(d=[\Q(a):\Q]\le3\).
If \(d=3\), necessarily \(c=a\) and \(1+x^{u-t}\) divides \(A\).
Writing \(M=A/(1+x^{u-t})\), the cofactor \(B\) is the product of
the other two conjugates of \(M\) times either \(1\) or \(1+x^k\)
for some \(k>0\).
\end{proposition}

\begin{proof}
The degree bound follows from Proposition~\ref{prop:affine-field}.
Suppose \(d=3\). Remove the monic \(G_0=\gcd(W_0,L)\) in \(\Q[x]\)
from \(A=W_0+aL\). The three conjugates of \(M=A/G_0\) are pairwise
coprime, since their pairwise differences are nonzero multiples of
\(L/G_0\), which is coprime to \(W_0/G_0\). All divide the rational
polynomial \(P/G_0=MB\). Therefore \(B=HM^{(2)}M^{(3)}\), where
\(M^{(2)},M^{(3)}\) are the other two conjugates of \(M\) and
\(H\in\Q[x]\) is monic.

The coefficient of \(a^2\) in the basis \(1,a,a^2\) of \(B\) is
\(H(L/G_0)^2\), by the elementary symmetric calculation above.
The endpoint weights \(1-a,1-c\) have degree at most one in \(a\), so
this nonzero polynomial has at most two terms. A monomial has no nonzero
root, and a binomial has only simple nonzero roots in characteristic zero.
Hence \(L/G_0\) has no nonzero root. All roots of \(1+rx^{u-t}\)
are therefore roots of \(G_0\) and of \(P\). They are algebraic units,
since \(P\) and its reciprocal are both monic integer polynomials.
For any such root \(\alpha\), the rational number
\(\alpha^{u-t}=-1/r\) is an algebraic unit, hence equals \(1\) or \(-1\).
If \(r=-1\), the root \(1\) would force \(P(1)=0\). Thus \(r=1\).
The rational algebraic integer \(v=c-a\) has absolute value less than
one, giving \(c=a\).

Finally \(G_0\) is coprime to \(x\) because \(W_0(0)=1\).
The nonzero roots of \(L=x^t(1+x^{u-t})\) are simple, so
\(G_0=1+x^{u-t}\). Now \(H(L/G_0)^2=x^{2t}H\) has at most two
terms. Both conjugates of \(M\) in \(B\) have constant term \(1\),
giving \(H(0)=1\).
Monicity yields the two possibilities stated.
\end{proof}

\subsection{An endpoint overlap for four fractional coefficients}

There is also a restriction on positions in the split \(2+4\). Yu's
argument for \(2+3\) forces the single interior weight to contribute at
two totals \cite[\S4]{yu}. With two interiors, each total can select a
different subset. Following those selected weights to their own totals
still forces an overlap.

\begin{proposition}\label{prop:four-overlap}
In the centered coordinates of Section~\ref{sec:weights}, suppose
\(F=\{0,p\}\) and \(G=\{0,x_1,x_2,q\}\), where \(0<x_1<x_2<q\).
Then
\[
                       p\in\{x_1,x_2,q-x_1,q-x_2\}.
\]
Thus some pair of fractional positions in \(G\) at distance \(p\)
joins an endpoint to an interior position.
\end{proposition}

\begin{proof}
Suppose all four distances in the statement differ from \(p\).
Recall that \(p\ne q\). Write the weights in \(F\) as \(a,c\) and
those in \(G\) as \(b=1-a,d,e,b'=1-c\), in their respective orders.
At total \(p\), the fractional pair contributes \(cb\). The partner
of position \(0\) in \(F\) is \(p\), which is neither a fractional
position of \(G\) nor an allowed unit by \eqref{eq:forbid}. The partner
\(p-q\) of the upper endpoint of \(G\) is also forbidden. The
remainder at \(p\) must therefore come from a nonempty subset of \(d,e\)
paired with units of the first factor. Reversing gives the same
conclusion at \(q\). The required sums are
\[
                   R_p=1-c+ac,\qquad R_q=1-a+ac .
\]

Take an interior of weight \(D\) at \(i\) selected at \(p\), and call the
other interior's position and weight \(j,L\). The unit at \(p-i\) on the
first die rules out a unit at \(i-p\) on the second. Those two units
would fill total zero, which already contains \(ab\). Now look at total
\(i\). The partner of position \(0\) of \(G\) is forbidden since
\(i\in G\). Unless \(i=p+j\), the remaining choices give
\begin{equation}\label{eq:field-interior}
                   1=aD+\epsilon L+\eta b',
                   \qquad \epsilon,\eta\in\{0,1\}.
\end{equation}
If \(i=p+j\), there are instead two fractional pairs. The partner
\(i-q=p-q+j\) of the upper endpoint is forbidden. Hence \(1=aD+cL\).
Also \(p-i=-j\) is a unit of the first die, so \(ab+L\le1\) at zero.

\smallskip\noindent
\emph{Unequal endpoint weights.}
By simultaneous reversal take \(a<c\). Then \(R_p<R_q\), so \(p\) selects
a single weight \(D=R_p\). The other weight satisfies either \(L=R_q\)
or \(L=R_q-R_p=c-a\). In \eqref{eq:field-interior}, \(aD<c\) forces
\(\epsilon=1\), giving \(aD+L\in\{c,1\}\).
If \(L=R_q\), then \(aD+L=1+a^2c>1\), and the exceptional case
\(i=p+j\) is impossible too since \(ab+L=1+a(c-a)>1\).
If \(L=c-a\), then \(aD+L=c-ac(1-a)<c\). The exceptional sum
\(aD+cL\) is smaller still. This rules out \(a<c\).

\smallskip\noindent
\emph{Equal endpoint weights.}
Now \(c=a,\ b'=b\), and \(R_p=R_q=H=1-ab\).
If \(p=x_2-x_1\), total \(x_2\) contains two fractional pairs. Its two
endpoint partners are forbidden, at \(x_2\) and at \(p-q+x_1\).
Thus \(a(d+e)=1\). Since \(d+e>1>H\), both \(p\) and \(q\) select a
singleton. If \(p\) selected \(d\) at \(x_1\), \eqref{eq:field-interior}
would give \(ad+e\in\{a,1\}\), whereas \(ad+e=1+(1-a)e>1\).
By reversal \(q\) cannot select \(e\) at \(x_2\). Hence \(e=d=H\),
forcing \(aH=1/2\), impossible for an algebraic integer.

We are left with eight distinct totals in \(F+G\), so
\eqref{eq:field-interior} holds for every interior selected at \(p\).
First suppose \(p\) selects a single weight \(D=H\).
Then \(aD+L\in\{a,1\}\), since \(aD<a\). At the position of the
other interior \(L\), its partner at \(0\) in \(F\) contributes \(aL\), and
the partner of \(0\) in \(G\) is forbidden. The remaining terms give
\[
                     1=aL+\epsilon a+\eta b+\theta D,
                \qquad \epsilon,\eta,\theta\in\{0,1\}.
\]
If \(L=a-aD=a^2b\), then \(0<aL<ab<\min(a,b)\).
Taking \(D\) leaves a gap \(ab-aL\) smaller than either available weight.
Omitting \(D\), either weight alone is too small and their sum is too
large. If \(L=1-aD=b(1+a^2)\), then \(aL>ab\) rules out \(D\),
and \(aL<a\) rules out filling the total with \(b\) alone. Thus
\(aL=b\), so \(a^3+a=1\). The polynomial \(z^3+z-1\) is irreducible
over \(\Q\) by the rational root test. We have \(L=a^2\) and
\(D=1-a+a^2\). With \(N_A,N_B\) the numbers of unit coefficients,
\[
             P(1)=(N_A+2a)(N_B+3-3a+2a^2)\in\Z .
\]
Reducing by \(a^3=1-a\), the coefficients of \(a^2\) and \(a\) must
vanish. The first gives \(2N_A-6=0\). The second then gives
\(2(N_B+1)=9\), an impossibility.

Finally, if \(p\) selects both interiors, \(d+e=H\).
Applying \eqref{eq:field-interior} once for each selected weight
gives \(ad+e=ae+d=a\), since both sums are less than \(H<1\).
Hence \(d=e\) and \((1+a)(1-a+a^2)=2a\). Factoring gives
\((a-1)(a^2+a-1)=0\), so \(d=e=a/(1+a)=1-a\).
Both dice now have a common weight for all their respective lighter
labels. Proposition~\ref{prop:constant} requires at least five such
labels on one die, ruling out this last case.
\end{proof}

\end{document}